\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\kiwititle{Independent sets in regular graphs}{Independent sets of each size in regular graphs}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
We prove Kahn's fixed-size independent-set conjecture. If $2d$ divides $n$, the disjoint union of $n/(2d)$ copies of $K_{d,d}$ maximizes the number of independent sets of each size among all $d$-regular graphs of order $n$. For each $4\le t\le n/2$, equality at size $t$ characterizes this union. At size three equality characterizes triangle-free graphs. When $n/2\ge d+3$, we give coefficientwise lower bounds on the deficit in terms of triangles and edges in the neighbourhoods of independent pairs.
\end{abstract}
\maketitle

\section{Introduction}

In a disjoint union of balanced complete bipartite graphs,
an independent set chooses at most one side of each component.
Kahn~\cite{ref2} conjectured that this simple restriction still leaves at least
as many choices of any prescribed size as in any other regular graph
of the same order and degree. We also determine when equality holds
at a single size. Throughout, graphs are finite and simple. We write
$F_G(z)=\sum_t i_t(G)z^t$ for the independence polynomial of $G$.

\begin{theorem}\label{th:upper} Let $d\ge1$ and $2d\mid n$. Every simple $d$-regular graph $G$ on $n$ vertices satisfies
\[
 \sum_{t\ge0} i_t(G) z^t\ \preceq\ \left(2(1+z)^d-1\right)^{n/(2d)} ,
\]
where $i_t$ counts independent sets of size $t$, and $\preceq$ denotes coefficientwise comparison. Equality of the polynomials is attained by the disjoint union of $n/(2d)$ copies of $K_{d,d}$.
\end{theorem}

Set $M=n/2$, $u=1+z$, $B=2u^d-1$ and $\Delta=B^{M/d}-F_G$.
Equality at size $t$ means $[z^t]\Delta=0$.

\begin{theorem}\label{th:eq}
Under the hypotheses of Theorem~\ref{th:upper}, let $0\le t\le M$.
Equality holds for every $G$ at $t\le2$. At $t=3$ equality holds
exactly when $G$ is triangle-free. For every $4\le t\le M$, equality
holds exactly when each component of $G$ is isomorphic to $K_{d,d}$.
\end{theorem}

Primes denote differentiation in $z$. Let $\mathcal T$ count triangles. Write $N(S)$ for the union of the
open neighbourhoods of the vertices of $S$, and $e(H)$ for the number
of edges of $H$. Summing over ordered independent pairs, define
\[
 L=\sum_{(v,w):\,v\ne w,\ vw\notin E(G)}e(G[N(\{v,w\})]).
\]
Each induced four-vertex path contributes its middle edge for both
orders of the endpoints.

\begin{theorem}\label{th:def}
Under the hypotheses of Theorem~\ref{th:upper}, if $M\ge d+3$, then
\[
 \Delta''\succeq \frac{6\mathcal T}d(u^{M-2}-u^{M-2-d}),
 \qquad \Delta'''\succeq\frac{2L}d(u^{M-3}-u^{M-3-d}).
\]
\end{theorem}

\subsection{Earlier work}
The total-count problem goes back to Alon~\cite{Alon}.
Kahn~\cite{ref2} proved the sharp bound for bipartite regular graphs,
and Galvin and Tetali~\cite{GT} obtained the weighted version.
Zhao~\cite{Z} extended the inequality for every nonnegative fugacity
to all regular graphs. See also the occupancy approach of Davies,
Jenssen, Perkins and Roberts~\cite{DJPR} and Zhao's survey~\cite{ZS}.
A pointwise inequality for positive $z$ need not hold coefficientwise.

Theorem~\ref{th:upper} is Kahn's fixed-size conjecture~\cite{ref2},
also stated in \cite[Conjecture~1.5]{CGT} and \cite[Conjecture~1]{ref1}.
Alexander and Mink~\cite[Theorem~1.9]{AM} proved the inequality
through size three and at size four for triangle-free graphs.
Their preprint also asserts that equality forces a union of copies
of $K_{d,d}$. This fails for $t\le3$, since for $d=2$ the cycle
$C_8$ attains equality at all those sizes.

Davies, Jenssen, Perkins and Roberts~\cite{stability} proved the
conjectured inequality for $t\ge\varepsilon n$ and all sufficiently
large $n$ depending on $d$ and $\varepsilon>0$
(see also \cite[Theorem~8]{ref1}). Davies, Jenssen and
Perkins~\cite[Theorem~3]{ref1} proved the conjecture, including strictness
for $4\le t\le M$ away from the block union, for all sufficiently large $n$
depending on $d$. Watanabe~\cite{ref3} studies prescribed counts on
fibres of bipartite covers under additional structural hypotheses.

My proof of Theorem~\ref{th:upper}, the equality cases of
Theorem~\ref{th:eq} and the deficit bounds of Theorem~\ref{th:def}
were merged into my repository on 15 December 2026 at 06:42 UTC~\cite{First}.
That revision also includes a separate bound under a maximum-degree
and edge constraint. Mani and Mittal~\cite{MM} proved the same
fixed-size inequality. Their
\href{https://github.com/cosecantai/kahns-conjecture/commit/cf9c986}{repository commit}
dated 10:22 UTC that day contains their paper and Lean proof.
Their preprint appeared on Hexagon on 16 December.
Their more general result \cite[Theorem~1.2]{MM} bounds the
independence polynomial of a graph on $m+x$ vertices with maximum
degree at most $d$ and at least $dx$ edges, where $-m\le x\le m$.
Their parameters $(t,m)$ correspond to our $(m,x)$. In particular,
\cite[Corollary~1.3]{MM} gives a bound for regular graphs even
when $2d$ does not divide $n$.

Both proofs differentiate the polynomial, interpolate between the
same values at multiples of $d$ and use convexity to reduce to the
endpoints of an interval. We work with induced subgraphs of a regular
graph. Our slope on the last short interval has a shorter formula
and is coefficientwise at least as large as theirs
\cite[Definition~2.2(iii) and Lemma~3.2]{MM}. Mani and Mittal
\cite[Section~6]{MM} record the elementary equality cases for
$t\le3$ and ask whether strictness for $4\le t\le M$ holds at
every admissible order. Theorem~\ref{th:eq} answers this question,
removing the order restriction in \cite[Theorem~3]{ref1}.

\subsection{Idea of the proof}
After choosing an independent set $S$, we may choose at most
$m=M-|S|$ more vertices. Let $m+x$ be the number still available.
Differentiation marks a choice of one such vertex $v$, replacing
$(m,x)$ by $(m-1,x-\ell_v)$, where $\ell_v$ counts its available
neighbours. Regularity gives the sum of the $\ell_v$ exactly.
Our upper bound interpolates between polynomials realized by whole
bipartite components and isolated vertices at multiples of $d$ in $x$.
Convexity lets us replace the decrements $\ell_v$ by mixtures of $0$
and $d$. Their sum exceeds $2dx$ by twice the edge count in $N(S)$.
Keeping this term for singletons and pairs yields Theorem~\ref{th:def}.

\section{Exposing an independent set}

Write $F_S$ for the independence polynomial of the vertices still available after choosing an independent set $S$. These are the vertices in $R=V(G)\setminus(S\cup N(S))$. Put
\[
 m=n/2-|S|,\qquad r=|R|,\qquad x=r-m=n/2-|N(S)|.
\]
Every independent set has at least as many neighbours as vertices, by counting its incident edges. Thus $0\le m$, $-m\le x\le m$, and $\deg F_S\le m$. For $v\in R$ let $\ell_v$ be its degree inside $R$. Passing to $S\cup\{v\}$ changes $(m,x)$ to $(m-1,x-\ell_v)$.

\begin{lemma}\label{lem:relations}
For every independent $S$ we have
\[
 F'_S=\sum_{v\in R} F_{S\cup\{v\}},\qquad
 \sum_{v\in R}\ell_v = 2dx+2e(G[N(S)])\ \ge\ 2dx.
\]
\end{lemma}
\begin{proof}
Differentiation marks one selected vertex in an extension of $S$.
For the second identity, all $d|S|$ edges out of $S$ go to $N(S)$.
The edges from $N(S)$ to $R$ therefore number
$d|N(S)|-d|S|-2e(G[N(S)])$. Subtracting this from $dr$ gives the claim.
\end{proof}

For $0\le jd\le m$ define
\[
 P_{m,j}=u^{m-jd}B^j,\qquad
 Q_{m,j}=P_{m,j}-P_{m,j-1}=u^{m-jd}B^{j-1}(u^d-1)\quad(j\ge1).
\]
At $x=jd$, $P_{m,j}$ is the polynomial for $j$ untouched complete bipartite blocks together with $m-jd$ available isolates.

\section{The envelope}

For $m\ge d$ we define a polynomial $H_m(x)$ for each real $x\in[-d,m]$.
We set $H_m(jd)=P_{m,j}$ for $0\le jd\le m$ and interpolate linearly
between consecutive such points. On $[-d,0]$ we continue the first line
backwards with slope $Q_{m,1}/d$.
If $j=\lfloor m/d\rfloor$ and $jd<m$, the next multiple $(j+1)d$
is outside the domain. On $jd<x\le m$ we choose twice the preceding
slope by setting
\[
 H_m(x)=P_{m,j}+\frac{2(x-jd)}d\,Q_{m,j}.
\]

\begin{lemma}\label{lem:convex}
Each coefficient of $H_m$ is nondecreasing and convex on $[-d,m]$,
and $H_m(x)\succeq u^{m+x}$ at integers $-d\le x\le0$.
For the slope comparisons, with $Q_j=Q_{m,j}$, we have
\begin{align*}
 Q_j&\preceq Q_{j+1}\preceq 2Q_j &&(1\le j,\ (j+1)d\le m),\\
 P_{m,j}-2Q_j&=u^{m-jd}B^{j-1}\succeq0 &&(1\le j,\ jd\le m).
\end{align*}
\end{lemma}
\begin{proof}
The differences $Q_{j+1}-Q_j$ and $2Q_j-Q_{j+1}$ are respectively
$u^{m-(j+1)d}B^{j-1}(u^d-1)^2$ and $u^{m-(j+1)d}B^{j-1}(u^d-1)$.
Both have nonnegative coefficients. The identity for $P_{m,j}-2Q_{m,j}$
follows by substitution. Since $Q_1\succeq0$, the slopes are nonnegative
and nondecreasing, including the final doubled slope when present.
On $[-d,0]$ the line joins $u^{m-d}$ to $u^m$. At each degree $t$ it
dominates the coefficients of $u^{m+x}$ because the sequence
$\binom at$ is convex for nonnegative integers $a$ by its second
differences.
\end{proof}

\section{The coefficientwise bound}

\begin{proposition}\label{prop:ind}
For every independent $S$ with $m\ge d$, we have $F_S\preceq H_m(x)$
if $0\le x\le m$, and $F_S\preceq u^{m+x}$ if $x\le0$.
\end{proposition}
\begin{proof}
The second assertion counts all subsets of $R$. We prove the first
by induction on $m$, starting at $m=d$.

\smallskip\noindent\emph{Base case.}
We first prove that for $1\le m\le d$ and $1\le t\le m$,
\[
 [z^t]F_S\le \frac{r}{m}\binom mt .
\]
If $r\le m$, this follows from $\binom rt\le(r/m)\binom mt$.
At $t=1$ we have equality, covering $m=1$. For $r>m$ and $t\ge2$
we argue by induction on $m$. By Lemma~\ref{lem:relations}, the mean
of $\ell_v$ is at least $2dx/r\ge x$ since $r\le2m\le2d$.
Thus after choosing $v$ the number $r-1-\ell_v$ of available vertices
averages at most $m-1$. The auxiliary estimate for $m-1$ gives
\[
 t[z^t]F_S\le \binom{m-1}{t-1}\sum_{v\in R}\frac{r-1-\ell_v}{m-1}
 \le r\binom{m-1}{t-1}.
\]
This proves the auxiliary estimate. At $m=d$ and $x\ge0$, the right
side of that estimate is $[z^t]H_d(x)$ because
$H_d(x)=u^d+(x/d)(u^d-1)$. Both constant terms equal one.

\smallskip\noindent\emph{Induction step.}
Suppose $m>d$ and $0\le x\le m$. For each $v\in R$ we have
$F_{S\cup\{v\}}\preceq H_{m-1}(x-\ell_v)$. For $x-\ell_v\ge0$
this follows by induction. At negative arguments we use the trivial
bound $F_{S\cup\{v\}}\preceq u^{m-1+x-\ell_v}$ together with
Lemma~\ref{lem:convex}.
If $x\le m-1$, convexity on $[x-d,x]$ gives
\[
 H_{m-1}(x-\ell_v)\preceq
 (1-\ell_v/d)H_{m-1}(x)+(\ell_v/d)H_{m-1}(x-d).
\]
In the sum over $v$, the weight on the lower endpoint is
$\sum_v\ell_v/d\ge2x$ by Lemma~\ref{lem:relations}. Decreasing it to
$2x$ while preserving the total weight $r=m+x$ can only increase the
bound by monotonicity. Therefore
\begin{equation}\label{eq:chord}
 F'_S \preceq (m-x)H_{m-1}(x)+2xH_{m-1}(x-d).
\end{equation}
When $x=m$, Lemma~\ref{lem:relations} forces every $\ell_v=d$, so
\eqref{eq:chord} holds with its first term omitted.
It remains to show that $H'_m(x)$ dominates the right side, denoted
by $J$. The constant terms of $F_S$ and $H_m(x)$ agree.

\smallskip\noindent\emph{First interval.}
For $0\le x\le d$ put $q=Q_{m-1,1}$. Both evaluations of $H_{m-1}$
are on the same line of slope $q/d$. Thus
\[
 J=(m+x)u^{m-1}+\bigl((m+x)x/d-2x\bigr)q,
 \qquad
 H'_m(x)=(m+x)u^{m-1}+\tfrac{x(m-d)}d q.
\]
Their difference is
\[
 H'_m(x)-J=\frac{x(d-x)}{d}\,Q_{m-1,1}\succeq0.
\]

\smallskip\noindent\emph{Later intervals.}
For $x>d$ we write $x=jd+y$ with $j\ge1$, $0<y\le d$, taking
the interval to the left when $d\mid x$. Then $b=m-jd\ge y$.
Put
\[
 A=P_{m-1,j},\qquad C=P_{m-1,j-1},\qquad Q=A-C.
\]
We have $H_{m-1}(x-d)=C+(y/d)Q$. Let $W=Q_{m-1,j+1}/d$ if $b>d$
and $W=2Q/d$ otherwise. Then $H_{m-1}(x)=A+yW$ whenever $x<m$.
At $x=m$ the factor $b-y$ below vanishes.

Write $H_m(x)=P_{m,j}+yV$. Since $B'=2du^{d-1}$, the product rule
gives $P'_{m,j}=bA+2jdC$. Expanding
\[
 J=(b-y)(A+yW)+2(jd+y)(C+yQ/d)
\]
cancels the terms $bA+2jdC$ in the difference, leaving
\begin{equation}\label{eq:diff}
 H'_m(x)-J=y\bigl[A-2C+V'-(b-y)W-2(j+y/d)Q\bigr].
\end{equation}

If $b\ge d$, then $dV=u^{b-d}B^j(u^d-1)$. Differentiating the
three factors in order yields
\[
 V'=(b-d)W+2j u^{b-1}B^{j-1}(u^d-1)+u^{b-1}B^j
 = (b-d)W+2jQ+A.
\]
The first term vanishes when $b=d$. In \eqref{eq:diff}, $2A-2C=2Q$
and the terms in $2jQ$ cancel. Thus
\[
 H'_m(x)-J=y(d-y)(2Q/d-W)\succeq0
\]
by Lemma~\ref{lem:convex} and the definition of $W$.

If $1\le b<d$, then $y\le b<d$, $W=2Q/d$ and
$dV=2u^bB^{j-1}(u^d-1)$. Here the same differentiation gives
\begin{align*}
 V'&=2bQ/d+4(j-1)u^{b+d-1}B^{j-2}(u^d-1)+2u^{b+d-1}B^{j-1}\\
   &=2bQ/d+4(j-1)Q_{m-1,j-1}+2C,
\end{align*}
with the middle term omitted throughout when $j=1$.
In \eqref{eq:diff}, the terms in $C$ cancel and
$2bQ/d-(b-y)W-2yQ/d=0$. Hence
\[
 H'_m(x)-J=
 y\bigl[A-2jQ+4(j-1)Q_{m-1,j-1}\bigr]
 \succeq y(A-2Q)\succeq0.
\]
Both inequalities follow from Lemma~\ref{lem:convex}, the first being
an equality for $j=1$. This completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:upper}]
The empty graph gives equality. Otherwise $m=x=M$ at $S=\varnothing$
and $d\mid M$, so Proposition~\ref{prop:ind} gives $F_G\preceq
P_{M,M/d}=B^{M/d}$. Each independent set in $K_{d,d}$ lies in one side,
giving polynomial $2u^d-1$ after correcting for the empty set. Since
polynomials multiply over components, the stated union attains equality.
\end{proof}

\section{Deficits and equality}

\begin{proof}[Proof of Theorem~\ref{th:def}]
For $m\ge d$ and $-d\le x\le m$, let $D_S=H_m(x)-F_S$.
This has nonnegative coefficients by Proposition~\ref{prop:ind}
and Lemma~\ref{lem:convex}. When $m>d$ and $x\ge0$, keeping the
excess weight $2e(G[N(S)])/d$ in the proof of \eqref{eq:chord} gives
\begin{equation}\label{eq:excess}
 D'_S\succeq\sum_{v\in R}D_{S\cup\{v\}}
 +\frac{2e(G[N(S)])}d\,(u^{m-1}-u^{m-1-d}).
\end{equation}
Indeed, for $x<m$ the difference $H_{m-1}(x)-H_{m-1}(x-d)$ dominates
$Q_{m-1,1}$ since every slope is at least $Q_{m-1,1}/d$. For $x=m$
the excess is zero by Lemma~\ref{lem:relations}.

Since $M\ge d+3$ and $d\mid M$, we have $M\ge2d$. If $|S|\le2$,
then $x\ge M-2d\ge0$ and $m>d$. We may therefore apply
\eqref{eq:excess} to the empty set, singletons and independent pairs.
As differentiation preserves coefficientwise inequalities, we obtain
\begin{align*}
 \Delta''&\succeq \sum_v D'_{\{v\}}
 \succeq \frac2d\sum_v e(G[N(v)])(u^{M-2}-u^{M-2-d}),\\
 \Delta'''&\succeq\sum_v D''_{\{v\}}
 \succeq\sum_{(v,w)} D'_{\{v,w\}}
 \succeq \frac{2L}{d}(u^{M-3}-u^{M-3-d}).
\end{align*}
Each triangle contributes three times to the first sum of edge counts. The
pair sum in the second line runs over precisely the ordered pairs
in the definition of $L$.
\end{proof}

\begin{lemma}\label{lem:path}
A connected triangle-free graph with at least one edge is complete
bipartite or contains an induced four-vertex path.
\end{lemma}
\begin{proof}
In the absence of such a path, every shortest path has length at most
two. Fix a vertex $v$. Its neighbourhood is independent. A vertex $w$
at distance two is adjacent to every neighbour of $v$, for if it missed
one, say $a$, then $a,v,b,w$ would induce a path for any common
neighbour $b$ of $v$ and $w$. Thus the vertices outside $N(v)$ all
share a neighbour and are independent by triangle-freeness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:eq}]
The first three coefficients are $1,n,\binom n2-nd/2$.
Inclusion-exclusion on triples gives
\[
 i_3(G)=\binom n3-|E(G)|(n-2)+n\binom d2-\mathcal T.
\]
The comparison graph is triangle-free, giving the assertion at size three.

Suppose $4\le t\le M$ and $M\ge d+3$. For $a\ge d$ the polynomial
$u^a-u^{a-d}$ has positive coefficients in degrees $1$ through $a$.
If $G$ has a triangle, Theorem~\ref{th:def} gives strictness in
degree $t-2$ of $\Delta''$, hence degree $t$ of $\Delta$.
If $G$ is triangle-free and has a component other than $K_{d,d}$,
that component cannot be complete bipartite by regularity.
Lemma~\ref{lem:path} supplies an induced four-vertex path, so $L>0$.
Now the bound on $\Delta'''$ gives strictness in degree $t-3$, as required.

It remains to treat $4\le t\le M<d+3$. For $d=1$, $G$ is a perfect
matching, so assume $d\ge2$.

First let $M=d$. If $G$ is triangle-free, then $G$ has $d^2$ edges
on $2d$ vertices, so Mantel's equality case gives $K_{d,d}$.
If $G$ has a triangle, choose a vertex $v$ of it.
For $S=\{v\}$ we have $r=m=d-1$, $x=0$ and
$e(G[R])=e(G[N(v)])>0$ by Lemma~\ref{lem:relations}.
Subsets containing a fixed edge of $G[R]$ show that
$F_S\preceq u^{d-1}$ is strict in degrees $2,\ldots,d-1$.
The weak bound holds at every singleton. Summing gives
$F'_G\preceq 2du^{d-1}=B'$ with the same strict degrees, hence
strictness in degrees $3,\ldots,d$ for $F_G$.

The only other possibility with $d\mid M$ is $d=2$, $M=4$.
The cycle lengths are $4+4$, $8$, or $3+5$, giving respectively
$4,2,0$ independent sets of size four by alternation on even cycles.
Attainment in all cases follows from Theorem~\ref{th:upper}.
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
In Lean, \texttt{kahn\_fixed\_size\_independent\_sets}
proves the inequality of Theorem~\ref{th:upper} for every $d\ge1$
and every $n$ divisible by $2d$. The archive includes attainment
and Theorem~\ref{th:eq}. The proofs of both bounds of
Theorem~\ref{th:def} appear separately in
\href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/KiwiLean/R549/RigidityExplicitDeficits.lean}{\texttt{RigidityExplicitDeficits.lean}}.
The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R549-SCOPE.md}{formalization notes}
in the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/graphs-and-algorithms/r549-kahn-fixed-size-independent-sets/PROOF.md}{repository copy}~\cite{Archive}
give the precise scope and sources of the Lean proof.

The 27 project modules accompany the manuscript in \path{anc/formalization}.
From the extracted ZIP's root directory, run \texttt{python3 anc/replay.py}
to verify their SHA-256 checksums and replay the proof.

The file \path{anc/chronology.json} contains the earlier texts
and the GitHub record of the merge of 15~December 2026
(commit \texttt{90faa9b998}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\end{document}